\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype,balance}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Two-point certificates for nonlinear quantum escape},pdfauthor={Mark Gladden},pdfsubject={C086 / WPG05c, research manuscript}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}

\newtheorem{lemma}{Lemma}

\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Tr}{Tr}

\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\Om}{\Omega}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\dd}{\mathrm d}
\newcommand{\pos}[1]{\left[#1\right]_+}
\title{Two-point certificates for nonlinear quantum escape}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{7 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
Can two-point data rule out destructive cancellation of a collective transition without determining the environment's higher correlations? We answer this question for four distinguishable spin flips coupled to a unique gapped environment ground state and four independent positive-energy output reservoirs. On a regular physical energy window, the complete sum of 24 chronological orders has the exact form $\A=-B_1B_2/y+\mathcal R$: two-point resolvent matrix elements determine the selected ground-state contribution, while the gap and probe norms bound $\mathcal R$. Finite-band integrated spectra, deterministic reading errors, and independent diagonal-tail bounds therefore give a sufficient positive lower bound on the selected order-$\lambda^8$ transition coefficient. A six-spin example gives the exact conditional bound $c_8(\B)>8\times10^{-31}$ in units $U=\hbar=1$; its band and tail premises are numerically corroborated, not rigorously enclosed. Exact cross spectra also yield a qualitative noncancellation criterion through an isolated resolvent pole. Near the selected pair threshold, a nonzero two-point product produces a $\delta^{-1}$ amplitude, but the shrinking window and soft output densities give $c_8(\B_\delta)\sim C\delta^2$ in the example. These are statements about a leading weak-contact coefficient, not a finite-contact lifetime.
\end{abstract}
\vspace{0.7em}]

\section{Introduction}\label{sec:intro}
Two-point correlations leave a basic ambiguity in nonlinear quantum dynamics. An environment may share its measured spectra with another environment and still have different higher correlations. Gassmann, Marquardt, and Bruder demonstrate the resulting difference in system dynamics by comparing a nonlinear bath with a linear replacement having the same force correlator~\cite{gassmann2002}. Makri's influence-functional analysis identifies higher multitime corrections to linear response~\cite{makri1999}. Non-Gaussian noise spectroscopy addresses this missing information by reconstructing higher spectra~\cite{norris2016,sung2019}.

We ask for less information and a more limited conclusion: can specified two-point data certify that a collective transition is nonzero? The transition considered here takes four distinguishable matter spins from the empty configuration to the fully flipped configuration, returns a separate quantum environment to its ground state, and releases positive energies into four independent outputs. We call this selected transition an escape channel. We do not assume that it is the only allowed channel or the leading contribution to total population loss.

The main result is a certificate at physical energies. In the complete fourth-order amplitude, four of the 24 chronological orders complete a chosen pair first. Projecting their middle resolvent onto the environment ground state gives a product of two-point matrix elements. The excitation gap and bounded probe norms give a uniform upper bound on the remainder, including every other history. When a lower bound on the product exceeds this remainder budget, cancellation is impossible. The estimate survives finite spectral bandwidth and deterministic errors provided that diagonal spectral tails are bounded independently. It yields a positive selected coefficient without a Gaussian closure or reconstruction of a four-point function.

The relevant factorization ideas are established. Xu, Rephaeli, and Fan constrain a two-photon scattering matrix through cluster decomposition~\cite{xu2013}; Xu and Fan express few-photon transport through time-ordered Green functions and their connected parts~\cite{xu2015}. Here the partition is by a specified intermediate ground projection in an attractive matter geometry, rather than by asymptotically separated photon clusters. The remainder is not the connected four-point cumulant: it also contains the other ground-return partitions. The contribution is the isolated-cut noncancellation condition and the explicit gap, norm, calibration, and tail budget for this transition problem.

Sections~\ref{sec:model}--\ref{sec:example} define the observable, prove the physical-window certificate, and give a nonvacuous conditional example. Section~\ref{sec:threshold} explains its threshold enhancement and phase-space cost. Section~\ref{sec:qualitative} gives the complementary exact-spectrum result, which needs no positive numerical margin. Supporting extensions concern larger even clusters and charged final records. Throughout, the amplitude coefficient is kept distinct from an irreducible kinetic generator: higher-order transport analyses show why a real sequential pole cannot simply be squared and integrated as a rate~\cite{koller2010,timm2011}.

\section{Model and observed data}\label{sec:model}
\subsection{Matter and output reservoirs}
Let $I=\{a,b,c,d\}$ label four distinguishable spin flips. For $S\subseteq I$, write $n(S)=|S\cap\{a,b,c\}|$ and $q(S)=\one_{d\in S}$. The matter energy relative to the empty configuration is
\begin{equation}\label{eq:cost}
 c(S)=U|S|-\beta {n(S)\choose2}-Wn(S)q(S),
 \qquad \beta=U+\epsilon/3.
\end{equation}
The seed $abc$ has energy $-\epsilon$; its first growth releases $G=3W-U$. The four-spin endpoint releases $E=\epsilon+G$. We use $U>0$, $\epsilon>0$, $G>0$, and positive pair detuning $\delta=U-\epsilon/3>0$; additional regularity conditions will be explicit.

Let $|S\rangle$ denote the matter configuration with precisely $S$ flipped. With tensor identities implicit, the uncoupled Hamiltonian is
\begin{equation}\label{eq:freeham}
 H_0=\sum_{S\subseteq I}c(S)|S\rangle\langle S|
       +H+\sum_i H_{o,i}.
\end{equation}
The initial state is $|\varnothing\rangle|\Om\rangle\bigotimes_i|0_i\rangle$, with energy zero. The selected final states have matter configuration $I$, marker state $\Om$, and output energies summing to $E$. These are uncoupled transition states used to define a weak-contact coefficient; no metastable interacting preparation is assumed.

The environment, called the marker to distinguish it from the energy outputs, has a self-adjoint Hamiltonian $H\ge0$ on $\mathcal H$ with unique normalized ground vector $\Om$. Put $P=|\Om\rangle\langle\Om|$ and $Q=1-P$, and assume
\begin{equation}\label{eq:resources}
 H\Om=0,\qquad QHQ\ge gQ,\qquad g>0.
\end{equation}
Its elementary probes $X_i=X_i^\dagger$ are bounded and centered:
\begin{equation}\label{eq:probes}
 \langle\Om|X_i|\Om\rangle=0,\qquad \norm{X_i}\le L_i.
\end{equation}
No Gaussian, commuting-probe, finite-dimensional, or entrywise-positivity assumption is made.

A convenient microscopic contact is
\begin{equation}\label{eq:contact}
 V=\lambda\sum_{i\in I}\bigl(\sigma_i^+X_iY_i+
                \sigma_i^-X_iY_i^\dagger\bigr),
\end{equation}
We take $\lambda$ real and the contact operators dimensionless, so $\lambda$ has units of energy. Each $Y_i$ acts on its own initially ground-state output. For its positive output Hamiltonian $H_{o,i}$ define the energy measure
\begin{equation}\label{eq:outputmeasure}
 P_i(J)=\langle0_i|Y_i^\dagger\one_J(H_{o,i})Y_i|0_i\rangle.
\end{equation}
The example uses bounded Weyl operators and probability measures of this form. A continuous part $p_i(e)\dd e$ and a vacuum atom may coexist. The energy measure is the operator form of an output $P(E)$ distribution~\cite{ingold1992}; energy-resolved records also occur in interference calculations~\cite{marquardt2003}. The theorem uses only a positive continuous part on its chosen window; atoms and other final records are retained as possible additional outcomes.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{figure1_geometry.pdf}
\caption{Matter geometry and the selected histories. (a) Seed bonds have attraction $\beta=U+\epsilon/3$; $d$ is linked to each seed spin by $W$. Arrows label the four independent output energies. (b) The two orders within each pair give four histories. Their intermediate ground projection $P/y$ produces $-B_1B_2/y$. The other twenty orders and the four selected $Q$ terms form $\mathcal R$. Matter bonds are distinct from the marker's microscopic hopping graph.}\label{fig:geometry}
\end{figure}

\subsection{Spectra and transition coefficient}
The calibration data are unsymmetrized, ordered ground-state cross spectra of specified probes, represented as finite complex measures
\begin{equation}\label{eq:cross}
 \mathsf C_{ji}(J)=\langle\Om|X_j\one_J(H)X_i|\Om\rangle.
\end{equation}
Centering removes their zero-energy atom. The convention is
\begin{equation}\label{eq:timecorrelator}
 \langle\Om|X_j(t)X_i|\Om\rangle
 =\int e^{-i\omega t}\,\mathsf C_{ji}(\dd\omega).
\end{equation}
Thus a local noise power spectrum alone does not provide the required cross data; in general their phases and operator ordering matter. Their Stieltjes transforms are
\begin{equation}\label{eq:F}
 F_{ji}(u)=\int_{(0,\infty)}\frac{\mathsf C_{ji}(\dd\omega)}{\omega+u}
 =\langle\Om|X_j(H+u)^{-1}X_i|\Om\rangle,
 \quad u>0.
\end{equation}
Diagonal measures are positive; cross measures need not be real or positive. Hermiticity gives $\mathsf C_{ij}=\overline{\mathsf C_{ji}}$ and $F_{ij}(u)=\overline{F_{ji}(u)}$ for real $u>0$. These Stieltjes transforms are not, by definition, retarded response susceptibilities. Throughout the paper ``two-point data'' refers to these specified probes and spectra, not an informationally complete measurement of the environment.
Cross-spectrum reconstruction and the ordering of quantum noise observables depend on the measurement protocol and prepared state~\cite{vonluepke2020,wangclerk2020}. Here the ground-state band integrals and deterministic error bounds are inputs, including any reconstruction error; the cited spectroscopy protocols are not assumed to establish these premises for this marker.

For output energies $e_i>0$ with $\sum_i e_i=E$, set
\begin{equation}\label{eq:shifts}
 s_S=c(S)+\sum_{i\in S}e_i.
\end{equation}
If $\pi$ is a permutation of $I$, let $S_k(\pi)$ contain its first $k$ elements. For the two outer denominators it is useful to define the reduced resolvent
\begin{equation}\label{eq:reduced}
 R_Q(s)=Q\bigl(H|_{Q\mathcal H}+s\bigr)^{-1}Q,
 \qquad \operatorname{Re}s>-g.
\end{equation}
Centering removes the ground projection at both outer positions. After factoring out $\lambda^4$ and the output matrix elements, the complete leading ground-return amplitude is
\begin{equation}\label{eq:amplitude}
\begin{split}
 \A(e)=-\sum_{\pi\in\mathfrak S_4}\langle\Om|X_{\pi_4}
 &R_Q(s_{S_3})X_{\pi_3}(H+s_{S_2})^{-1}\\[-2pt]
 &\times X_{\pi_2}R_Q(s_{S_1})X_{\pi_1}|\Om\rangle .
\end{split}
\end{equation}
The sign comes from three negative intermediate energy denominators. Each contact acts once on its output, so that output's final energy already contributes to every subsequent denominator. Equation~\eqref{eq:amplitude} contains all 24 orders and the entire marker Hilbert space. Where all shifts are positive, it equals the expression with three full resolvents. The reduced form also defines the removable value at a zero outer shift; the unprojected inverse alone would be undefined there. Only the middle ground pole used below is retained.

Choose a compact box $\B$ in $(e_a,e_b,e_d)$, with $e_c=E-e_a-e_b-e_d$. On a regular box define
\begin{equation}\label{eq:c8}
 c_8(\B)=2\pi\int_{\B}\dd e_a\dd e_b\dd e_d\,
       \prod_{i\in I}p_i(e_i)\,|\A(e)|^2.
\end{equation}
Integrating the energy-conservation delta function over $e_c$ gives this measure without a surface-area factor. With the dimensionless-contact convention and $\hbar=1$, $\A$ has units energy$^{-3}$ and $c_8$ has units energy$^{-7}$. It is the selected coefficient multiplying $\lambda^8$ in the leading Golden-rule expression when that expansion applies. We do not infer an inequality for the exact decay rate at an arbitrary nonzero $\lambda$. ``Complete'' describes the coherent history sum for this endpoint; $\B$ selects only a portion of its output records.

\section{Physical-window certificate}\label{sec:quantitative}
Assume $\B$ lies strictly inside the positive-energy simplex and
\begin{equation}\label{eq:positivebox}
 \underline s_S:=\inf_{e\in\B}s_S(e)>0
 \quad (\varnothing\ne S\subsetneq I).
\end{equation}
Define
\begin{equation}\label{eq:B12}
\begin{aligned}
 y(e)&=s_{ab}=\delta+e_a+e_b,\\
 B_1(e)&=F_{ba}(s_a)+F_{ab}(s_b),\\
 B_2(e)&=F_{dc}(s_{abc})+F_{cd}(s_{abd}).
\end{aligned}
\end{equation}
Select the four orders $abcd,bacd,abdc,badc$, which complete $ab$ first, and insert
\begin{equation}\label{eq:PQ}
 (H+y)^{-1}=P/y+Q(H+y)^{-1}Q.
\end{equation}
At physical $y>0$ this gives the exact identity
\begin{equation}\label{eq:split}
 \boxed{\A(e)=-\frac{B_1(e)B_2(e)}{y(e)}+\mathcal R(e).}
\end{equation}
The two possible first-pair orders give $B_1$; the two possible remaining orders give $B_2$. The remainder contains the other twenty orders and the excited middle part of the selected four. No virtual history is discarded. This is an exact projection identity, not a factorization assumption about four-point correlations.

Let $L_\Pi=\prod_i L_i$ and, for each order, set
\begin{equation}\label{eq:dpi}
 d_\pi=\begin{cases}
 g+\underline s_{ab},&S_2(\pi)=\{a,b\},\\
 \underline s_{S_2(\pi)},&\text{otherwise}.
 \end{cases}
\end{equation}
The computable remainder budget is
\begin{equation}\label{eq:Rstar}
 R_* =L_\Pi\sum_{\pi\in\mathfrak S_4}
 \frac{1}{(g+\underline s_{S_1})d_\pi(g+\underline s_{S_3})}.
\end{equation}

\begin{theorem}[Physical-window certificate]\label{thm:physical}
For the model of Section~\ref{sec:model}, with $\delta>0$, assume \eqref{eq:resources}, \eqref{eq:probes}, and \eqref{eq:positivebox}. Suppose $|B_1(e)|\ge b_1$ and $|B_2(e)|\ge b_2$ throughout $\B$, where $b_1,b_2\ge0$. Put $y_{\max}=\sup_{\B}y$ and
\begin{equation}\label{eq:floor}
 \ell_{\B}=\pos{b_1b_2/y_{\max}-R_*},\qquad [t]_+=\max(t,0).
\end{equation}
Then $|\A(e)|\ge\ell_{\B}$ throughout $\B$. If $p_i\ge p_{i,\min}>0$ on the respective energy ranges,
\begin{equation}\label{eq:ratefloor}
 c_8(\B)\ge2\pi |\B|\prod_i p_{i,\min}\,\ell_{\B}^{2}.
\end{equation}
\end{theorem}
\begin{proof}
Centering places $X_{\pi_1}\Om$ and $\langle\Om|X_{\pi_4}$ in $Q$. The first and last resolvents are therefore bounded on the vectors used by $(g+s_{S_1})^{-1}$ and $(g+s_{S_3})^{-1}$. The twenty unselected middle resolvents have norm at most $s_{S_2}^{-1}$; the selected four remainders have $Q$ at their middle cut and norm at most $(g+y)^{-1}$. Multiplication by the four probe norms and summation prove $|\mathcal R|\le R_*$. The reverse triangle inequality in \eqref{eq:split} gives \eqref{eq:floor}, and the positive integral \eqref{eq:c8} gives \eqref{eq:ratefloor}.
\end{proof}

The proof also applies to unbounded $H$ with continuous excited spectrum: the resolvents used are bounded by spectral calculus. Explicit lower bounds on the gap and upper bounds on the probe norms are indispensable resources. Unknown higher correlations enter $\mathcal R$, but they need not be reconstructed. If $\ell_{\B}=0$, this test is inconclusive. Degenerate ground spaces, uncentered probes, and boxes crossing intermediate shells are outside this theorem as stated.

\subsection{Finite-band calibration}\label{sec:calibration}
For a cutoff $\Lambda>0$, a reading $\widehat F_{ji}(u_0)$ estimates the band integral
\begin{equation}\label{eq:band}
 \int_{(0,\Lambda]}\frac{\mathsf C_{ji}(\dd\omega)}{\omega+u_0}
\end{equation}
with deterministic absolute error $\eta_{ji}$. This is an integrated spectral observable, not a single frequency sample. In addition assume independently established diagonal tail budgets
\begin{equation}\label{eq:tail}
 \norm{\one_{(\Lambda,\infty)}(H)X_i\Om}^{2}\le T_i.
\end{equation}
Spectral Cauchy--Schwarz and the resolvent identity give
\begin{equation}\label{eq:error}
\begin{aligned}
 |F_{ji}(u_0)-\widehat F_{ji}(u_0)|
 &\le\eta_{ji}+\frac{\sqrt{T_iT_j}}{\Lambda+u_0},\\
 |F_{ji}(u)-F_{ji}(u_0)|
 &\le\frac{L_iL_j|u-u_0|}{(g+u_{\min})^2},
\end{aligned}
\end{equation}
where $u,u_0\in I\subset(0,\infty)$ and $u_{\min}=\min I$ for the compact argument interval $I$. For the four terms of \eqref{eq:B12}, let $\Delta_k$ be the corresponding first bound plus the maximum of the second bound on $\B$. Then
\begin{equation}\label{eq:bcal}
\begin{aligned}
 b_1&=\pos{|\widehat F_{ba}+\widehat F_{ab}|-\Delta_1-\Delta_2},\\
 b_2&=\pos{|\widehat F_{dc}+\widehat F_{cd}|-\Delta_3-\Delta_4}
\end{aligned}
\end{equation}
are valid inputs to Theorem~\ref{thm:physical}. For real-part readings, apply the error inequality to $\operatorname{Re}F$ and use $|B_j|\ge|\operatorname{Re}B_j|$. Absolute values of the real sums therefore give conservative lower bounds with the corresponding real-part error budgets. No statistical independence of the reading errors is assumed. At a common argument the real readings for $F_{ba}$ and $F_{ab}$ coincide by Hermiticity; they need not be measured twice, although both occurrences and both variation budgets enter \eqref{eq:bcal}.

The tail premise cannot be replaced by a quiet observed band. Take $H=\operatorname{diag}(0,1,9)$ and centered Hermitian star probes whose ground-to-excited vectors are $(\sqrt{0.1},\sqrt{0.5})$ and $(\sqrt{0.1},-\sqrt{0.5})$. Their norms are $\sqrt{0.6}<1$. At $u=1$, the band below $\Lambda=2$ contributes $0.05$, but the omitted tail contributes $-0.05$. The full cross transform is zero. Positive diagonal spectra therefore do not make a band-limited cross reading a noncancellation certificate.

\subsection{What the data determine}
The theorem is applied by first bounding the matter shifts and the gap and probe norms, then forming the four calibration budgets and testing $b_1b_2/y_{\max}>R_*$. Matter-parameter and energy-calibration uncertainties, if present, must also be included in those shift extrema and argument intervals. The displayed example below uses fixed matter parameters and does not supply a tolerance for their uncertainty.

The information left undetermined has a simple operator form. Relative to $\mathbb C\Om\oplus Q\mathcal H$, write
\begin{equation}\label{eq:probecompletion}
 X_i=\begin{pmatrix}0&v_i^\dagger\\ v_i&A_i\end{pmatrix},
 \qquad v_i=QX_i\Om.
\end{equation}
Fixing $H$ and the $v_i$ fixes every ground two-point spectrum. Varying the Hermitian blocks $A_i$ while retaining the common norm bounds can change the four-point amplitude. The supplied finite-dimensional completions exhibit this freedom. For two such environments with identical relevant spectra and common resources, \eqref{eq:split} gives $|\A_1-\A_2|\le2R_*$. A positive floor certifies noncancellation uniformly over this allowed ambiguity; it does not reconstruct the amplitude.

\section{A conditional six-spin example}\label{sec:example}
Set $U=1$, $W=0.37$, $\delta=5\times10^{-6}$, and hence
\begin{equation}\label{eq:parameters}
 \epsilon=2.999985,\qquad G=0.11,\qquad E=3.109985.
\end{equation}
Choose $e_a,e_b\in[\delta,2\delta]$ and $e_d\in[0.049,0.051]$. Then
\begin{equation}\label{eq:boxnumbers}
\begin{aligned}
 e_c&\in[3.058965,3.060975],\\
 y&\in[1.5,2.5]\times10^{-5},\qquad |\B|=5\times10^{-14}.
\end{aligned}
\end{equation}
Every proper shift is positive; their exact minima are listed in Appendix~\ref{app:arithmetic}. We use the conservative gap and norm resources $g=4$, $L_i=1$, and the calibration premises
\begin{equation}\label{eq:resourcevalues}
 \Lambda=15,\quad
 T_i\le5\times10^{-6},\quad\eta_k\le10^{-6}.
\end{equation}
Table~\ref{tab:readings} states the real-part calibration premises, treated as exact decimal inputs with the indicated errors.

\begin{table}[tb]
\centering\small
\caption{Band-integral inputs for the four terms at the center of $\B$. The first two rows share one real-part datum. Each real-part reading has absolute error at most $10^{-6}$; the separate tail bounds in \eqref{eq:resourcevalues} are also required. These values are synthetic calibration inputs, not experimental measurements.}\label{tab:readings}
\begin{tabular}{@{}lll@{}}\toprule
Transform & Argument $u_0$ & Real-part reading\\\midrule
$F_{ba}$ & $1.0000075$ & $-0.00704405$\\
$F_{ab}$ & $1.0000075$ & $-0.00704405$\\
$F_{dc}$ & $0.0600000$ & $-0.00123576$\\
$F_{cd}$ & $0.3100200$ & $-0.00109689$\\\bottomrule
\end{tabular}
\end{table}

Evaluation with rational arithmetic, including all 24 terms in \eqref{eq:Rstar}, gives
\begin{equation}\label{eq:exactnumbers}
\begin{aligned}
 b_1&>0.0140852750006,\\
 b_2&>0.0022151686428,\\
 R_*&<0.3216160718591,\\
 b_1b_2/y_{\max}-R_*&>0.9264343084>9/10.
\end{aligned}
\end{equation}
Thus $|\A|>0.9$ over the entire box, conditional on the stated premises. In dimensional variables the amplitude bound has units $U^{-3}$.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{figure2_budget.pdf}
\caption{The physical-window certificate in amplitude units $U^{-3}$. The lower selected contribution $b_1b_2/y_{\max}\simeq1.24805$ exceeds the full remainder budget $R_*\simeq0.321616$, leaving a conditional margin $\ell_{\B}\simeq0.926434$. The bars evaluate exact rational expressions from the stated premises; they are not fitted or measured amplitudes.}\label{fig:budget}
\end{figure}

For the independent harmonic outputs use
\begin{equation}\label{eq:poisson}
\begin{aligned}
 P_o&=\exp(-1)\left[\delta_0+\sum_{n\ge1}\nu^{*n}/n!\right],\\
 \nu(e)&=\frac{3e}{16}\sqrt{1-e^2/16}\,\one_{(0,4)}(e).
\end{aligned}
\end{equation}
Here $\int\nu(e)\dd e=1$ and all convolution terms are nonnegative. On the box, $e^2<12$, so the continuous density satisfies $p(e)\ge \exp(-1)\nu(e)>e/32$. Combining this with $2\pi>6$ and \eqref{eq:exactnumbers} yields the exact conditional inequality
\begin{equation}\label{eq:smallfloor}
 \boxed{c_8(\B)>8\times10^{-31}.}
\end{equation}
The exact rational lower number before rounding is approximately $8.6839428556\times10^{-31}$; its fraction and arithmetic are supplied with the manuscript. This is a positivity certificate, not a useful rapid-decay estimate.

\subsection{Microscopic realization and evidence}
A connected marker made of two three-spin cells realizes the relevant structure. It has onsite energy $6$, intracell density coupling $0.9$, intracell hopping $+0.36$, intercell hopping $-0.45e^{if}$ with $f=0.41$, intercell density coupling $0.24$, and a triple-creation term of magnitude $0.75$ and phase $\phi$. Appendix~\ref{app:marker} gives its full Hamiltonian. All $2^6=64$ marker states are retained. Charge modulo three gives exact blocks, not a Hilbert-space truncation.

Exact Gershgorin row sums and interlacing give a unique charge-zero ground state and gap at least $4.08$. The probes are single-spin Pauli $X$ operators, with norm one and exactly zero ground expectation by charge selection. These gap, norm, and centering resources have analytic support. Positive intracell hopping on a triangle prevents a basis-diagonal gauge from making all its off-diagonal hopping entries negative. The complex hopping phase produces complex transfer functions, so the example does not rely on pathwise-positive amplitudes.

Double-precision diagonalization gives tail weights about $4.01114\times10^{-6}$ and real band integrals consistent with Table~\ref{tab:readings}. Those small margins have not been certified by interval arithmetic. The logical status of \eqref{eq:smallfloor} is therefore exact implication from explicit premises; the microscopic satisfaction of the calibration and tail premises is numerically corroborated. Full complex synthetic readings together with the sharper one-quantum output-density floor give a floating lower estimate of about $1.47368\times10^{-29}$, and $7^3$-node quadrature gives $c_8(\B)\simeq1.23632\times10^{-28}$. Neither number replaces the conditional proof.

\begin{table}[tb]
\centering\small
\caption{Evidence for the six-spin example. The last column distinguishes the theorem's inputs from their microscopic verification.}\label{tab:status}
\begin{tabularx}{\columnwidth}{@{}lX@{}}\toprule
Resource or conclusion & Status\\\midrule
Gap, norms, centering & Analytic; spectral gap $\ge4.08$, $\|X_i\|=1$, and $\langle X_i\rangle=0$.\\
Band readings & Numerical discrepancies $<4.5\times10^{-9}$ against the stated $10^{-6}$ error allowance.\\
Diagonal tails & Numerical maximum $\simeq4.01114\times10^{-6}$; premise $5\times10^{-6}$.\\
Output floor & Analytic, using one nonnegative occupation sector.\\
$c_8(\B)>8\times10^{-31}$ & Exact rational implication from all premises; no rigorous enclosure of the microscopic readings or tails.\\\bottomrule
\end{tabularx}
\end{table}

The final matter release is below the analytically certified marker gap, so excited marker final states are unavailable for this particular endpoint. Other matter endpoints and output-energy regions are not excluded. In particular, no trimer cancellation identity from a real reference model is assumed for this complex-hopping witness.

\section{Pair-threshold scaling}\label{sec:threshold}
Fix the marker, $U>0$, $U/3<W<U/2$, and a compact interval $0<d_-\le e_d\le d_+<G$. Let $\delta\downarrow0$, $\epsilon=3(U-\delta)$, and
\begin{equation}\label{eq:scaledbox}
 e_a=\delta u,\quad e_b=\delta v,\quad u,v\in[1,2].
\end{equation}
Only the selected pair-ground denominator becomes small: $y=\delta(1+u+v)$. All the unselected middle shifts and the excited denominator in the selected orders remain bounded away from zero. Equation~\eqref{eq:Rstar} therefore gives $\mathcal R=O(1)$ uniformly. Define
\begin{equation}\label{eq:limB}
\begin{aligned}
 B_1^0&=F_{ba}(U)+F_{ab}(U),\\
 B_2^0(d)&=F_{dc}(G-d)+F_{cd}(U-2W+d).
\end{aligned}
\end{equation}
The resolvent identity proves the uniform limit
\begin{equation}\label{eq:scaledamp}
 \delta\A_\delta(u,v,d)
 =-\frac{B_1^0B_2^0(d)}{1+u+v}+O(\delta).
\end{equation}
Since $B_1^0=2\operatorname{Re}F_{ba}(U)$, a nonzero cross measure alone does not guarantee that this threshold factor is nonzero. A nonzero $B_1^0$ and a $B_2^0$ bounded away from zero yield uniform $\delta^{-1}$ enhancement; if the product vanishes, the limit formula remains valid without that conclusion. Environments with the same relevant two-point functions and common gap/norm resources share this leading scaled amplitude. Their full amplitudes can still differ through higher correlations.

Suppose $p_a(e)\sim\kappa_a e^{\alpha_a}$ and $p_b(e)\sim\kappa_b e^{\alpha_b}$ as $e\downarrow0$, with $\alpha_a,\alpha_b>-1$, with $\kappa_a,\kappa_b>0$, and assume the other two densities are continuous and positive on neighborhoods of the limiting energy intervals. Changing variables in \eqref{eq:c8} gives
\begin{equation}\label{eq:scaling}
 c_8(\B_\delta)=\delta^{\alpha_a+\alpha_b}\,[C+o(1)].
\end{equation}
The measure contributes $\delta^2$, while the squared amplitude contributes $\delta^{-2}$. The soft output densities supply the remaining powers. Appendix~\ref{app:threshold} gives $C$ and the uniform bounds. For \eqref{eq:poisson}, $\alpha_a=\alpha_b=1$, and smoothness gives the bracket error $O(\delta)$:
\begin{equation}\label{eq:delta2}
 c_8(\B_\delta)=\delta^2[C+O(\delta)],\qquad
 C\simeq4.94692\times10^{-18}.
\end{equation}

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{figure3_threshold.pdf}
\caption{Threshold scaling on the selected shrinking box. (a) Full 24-order amplitude quadrature ($5^3$ nodes) and the limiting prediction $C\delta^2$. (b) The normalized coefficient $c_8/(C\delta^2)$ resolves their small difference. The coefficient decreases despite the $\delta^{-1}$ amplitude enhancement. These are numerical coefficient integrals, not interval-certified bounds.}\label{fig:threshold}
\end{figure}

The order of limits is fixed: first the weak-contact coefficient at each positive $\delta$, then $\delta\downarrow0$. Taking $\delta$ to zero at fixed $\lambda$ can invalidate unresummed perturbation theory. Equations~\eqref{eq:scaling}--\eqref{eq:delta2} concern the selected shrinking box, not the whole energy simplex or a macroscopic decay law.

\section{Exact-spectrum noncancellation}\label{sec:qualitative}
Exact spectra provide a complementary nonvanishing test even when a conservative physical-window floor is zero. For this global statement take
\begin{equation}\label{eq:qualreg}
 0<\epsilon<3U,\qquad U/3<W<U/2,\qquad g>\epsilon.
\end{equation}
These are sufficient regularity conditions for the cut argument. All proper matter costs except that of $abc$ are positive. The possible $abc$ ground pole has zero residue in the ground-return amplitude because $\langle\Om|X_dP=0$; its excited part is bounded away from zero by $g-\epsilon$. The physical amplitude is consequently regular. Theorem~\ref{thm:physical} requires positive shifts only on its selected box and does not require $g>\epsilon$.

\begin{proposition}[Exact-data noncancellation]\label{prop:qualitative}
Under \eqref{eq:resources}--\eqref{eq:probes} and \eqref{eq:qualreg}, suppose the cross measures $\mathsf C_{ba}$ and $\mathsf C_{dc}$ are nonzero. If the four independent continuous output densities have positive product on a nonempty open subset of the physical energy simplex, the complete leading ground-return coefficient has a strictly positive contribution there.
\end{proposition}

To see the mechanism, use independent coordinates
\begin{equation}\label{eq:xyz}
 x=U+e_a,\quad y=\delta+e_a+e_b,\quad
 z=-\epsilon+e_a+e_b+e_c.
\end{equation}
Continue analytically to $y=0$, $0<x<\beta$, $0<z<W$. Every other proper-subset shift is positive there (Appendix~\ref{app:cut}). The four orders $abcd,bacd,abdc,badc$ alone carry the ground pole, with residue
\begin{equation}\label{eq:residue}
\begin{split}
 \Res_{y=0}\A={}&-\bigl[F_{ba}(x)+F_{ab}(\beta-x)\bigr]\\
 &\times\bigl[F_{dc}(z)+F_{cd}(W-z)\bigr].
\end{split}
\end{equation}
An elementary analytic lemma shows that $F(x)+K(b-x)$ cannot vanish identically on an interval in $(0,b)$ for positive-energy resolvent matrix elements unless $F=K=0$. It follows by gluing the two half-plane functions and applying Liouville's theorem. Thus the nonzero cross measures make \eqref{eq:residue} nonzero. Analytic continuation precludes an amplitude identically zero on a physical open set; positivity of the output integral proves the proposition.

Some energies at the continued cut are negative. They are proof variables, not permitted emissions. Theorem~\ref{thm:physical} supplies the separate physical-energy bound. Appendix~\ref{app:matching} records the related sufficient matching criterion for larger even clusters. Neither result is a necessary classification of nonlinear escape.

\section{Scope and supporting extensions}\label{sec:boundaries}
\paragraph{Equal spectra and symmetry.}
The six-spin phase family has identical ordered two-time correlations for its specified elementary probes at all times and temperatures in the isolated marker Gibbs state. Charge-modulo-three selection also makes its ground-return four-flip amplitude phase independent. It is therefore a matched-data control, not an example of two equal-spectrum markers with different four-flip amplitudes. The latter freedom is exhibited by the completions in \eqref{eq:probecompletion}. Three insertions can carry total charge $\pm3$ and need not be phase independent. Appendix~\ref{app:marker} gives the precise symmetry statement.

\paragraph{Other clusters and final records.}
Appendix~\ref{app:matching} extends the exact-spectrum argument to ordered pair matchings of larger even clusters and records why that condition is sufficient rather than necessary. A separate species-preserving marker can forbid this endpoint's ground return without forbidding every transition: an energetically allowed excited marker record may carry the missing charge. For a ground-return seed coefficient $\mathcal S_{abc}$ and a final marker eigenvector $|f\rangle$, the six orders ending in $d$ give, under the conditions of Appendix~\ref{app:charged},
\begin{equation}\label{eq:charged}
 \Res_{y_s=0}\A_f=-\langle f|X_d|\Om\rangle\mathcal S_{abc},
 \quad y_s=e_a+e_b+e_c-\epsilon.
\end{equation}
This is a resolved-record noncancellation statement away from a real sequential pole. That pole is not squared and integrated as a finite kinetic rate~\cite{koller2010,timm2011}. With a ground multiplet the corresponding condition is a conditional operator overlap, not a product of separately averaged probabilities~\cite{xu2017}.

\paragraph{Output independence.}
The product measure in \eqref{eq:c8} is a physical resource assumption. Correlated outputs require a different spectral description. A separate finite-core construction in the deferred-findings note permits cancellation by tailoring correlations independently at different Bohr frequencies. It does not satisfy the independent-output hypothesis here.

\balance
\section{Discussion and evidence}\label{sec:evidence}
The result separates a positive inference from an incomplete description: a selected ground-state contribution is fixed by two-point spectra, and a resource bound controls what those data leave unknown. Both the physical-window theorem and the exact-spectrum proposition have analytic proofs. The former can be applied with finite errors; the latter can establish nonvanishing even when a conservative numerical floor is inconclusive. These are bounds on the defined on-shell perturbative integral. Its interpretation as a time-local transition rate requires a controlled dynamical limit, which is not established here for this four-flip setting.

The example's evidence has three distinct levels. The gap, centering, and norm statements are analytic. The displayed rational floor is an exact implication from explicitly listed calibration and tail premises. Satisfaction of those last premises by the six-spin Hamiltonian is corroborated by floating-point diagonalization, without rigorous spectral enclosures. The computational supplement reproduces the supplied numerical checks and adds a separate computational-basis calculation of the 24-order amplitude at selected points. Neither calculation upgrades sampled or floating evidence to a uniform proof.

The supplied Lean companion concerns a different closed equilibrium chain: it establishes a finite-volume ground line and a positive-frequency window on a volume-dependent coupling interval. It does not formalize the certificates in this article. Its exact model, quantifiers, historical acceptance and portability limits remain in the separate formal-evidence note. The analytic arguments here do not depend on that companion; no new Lean proof or build is claimed.

The useful scope is narrow. The nonvacuous example uses a pair detuning of $5\times10^{-6}U$ and a small output window; the same estimate gives no positive floor in the older small-release control. Its tiny coefficient supplies no practical timescale. Rigorous enclosures of the microscopic calibration premises would close the example's remaining conditional step. A less conservative window, uncertainty bounds for the matter parameters, and controlled nonzero-contact dynamics are separate further questions. In particular, the selected-window threshold law cannot be substituted for the full-simplex coefficient, a survival law, or thermodynamic nucleation.

\section*{Author contribution and AI involvement}
Mark Gladden, through EQP AI, directed the research objectives, oversaw the AbPh candidate and research pipeline, and made continuation and publication decisions. Generative AI systems contributed substantially to research development, mathematical derivations, computational and verification assistance, literature work, and manuscript drafting. This statement does not attribute every calculation, proof, or formalization personally to Mark Gladden. The author is responsible for the final scientific review and any submitted version. The cited researchers are acknowledged for the specific results and methods used; citation implies neither participation nor endorsement.

\vspace{3pt}
\clearpage\onecolumn
\section*{Availability}
The accompanying package includes editable LaTeX, proofs, reproducible calculation and figure sources, a claim-to-source map, a source/version index, unchanged scientific archives, and the complete supplied accepted formal companion. All 14 inherited comparison full texts and the three additional versioned comparison full texts are included locally. The source index distinguishes saved-file identity checks from the independent AI review's targeted reading scope and records the unavailable Makri full text. Frozen submitted inputs and the returned assessment and revision are preserved in provenance. A public versioned archive location has not yet been assigned. The numerical and formal reproducibility limits are stated in the companion notes.

\appendix
\renewcommand{\theequation}{\thesection\arabic{equation}}
\counterwithin*{equation}{section}
\section{Calibration arithmetic and the output floor}\label{app:arithmetic}
For clarity, let $I\subset(0,\infty)$ be a compact argument interval and require its calibration point $u_0\in I$. The per-reading error budget used in Section~\ref{sec:calibration} is
\begin{equation}\label{eq:fullbudget}
 \Delta_{ji}(I;u_0)=\eta_{ji}+\frac{\sqrt{T_iT_j}}{\Lambda+u_0}
 +\frac{L_iL_j\max_{u\in I}|u-u_0|}{(g+\inf I)^2}.
\end{equation}
The tail term follows by writing the spectral projection $\Pi_>=\one_{(\Lambda,\infty)}(H)$ on both sides of the resolvent:
\begin{equation}
 \abs{\langle\Om|X_j\Pi_>(H+u_0)^{-1}\Pi_>X_i|\Om\rangle}
 \le\frac{\norm{\Pi_>X_j\Om}\norm{\Pi_>X_i\Om}}{\Lambda+u_0}.
\end{equation}
For variation in $u$, use
$(H+u)^{-1}-(H+u_0)^{-1}=(u_0-u)(H+u)^{-1}(H+u_0)^{-1}$
on the excited vectors. This proves \eqref{eq:fullbudget}, including complex cross measures. A bound on the real part alone follows by taking its real part before applying the same inequality. Four such budgets give \eqref{eq:bcal}.

All shifts are affine functions of the three independent energies, so their extrema on a box occur at its eight corners. Table~\ref{tab:physicalshiftmin} gives their exact minima for the example, in units $U=1$.
\begin{table}[htb]
\centering
\caption{Exact physical-window shift minima for the conditional example, in units $U=1$. Each is the minimum of an affine function at the box corners.}\label{tab:physicalshiftmin}
\begin{tabular}{@{}lrlr@{}}\toprule
Subset & Minimum shift & Subset & Minimum shift\\\midrule
$a,b$ & $1.000005$ & $ad,bd$ & $1.679005$\\
$c$ & $4.058965$ & $cd$ & $4.739965$\\
$d$ & $1.049$ & $abc$ & $0.059$\\
$ab$ & $0.000015$ & $abd$ & $0.309015$\\
$ac,bc$ & $3.058980$ & $acd,bcd$ & $3.369980$\\\bottomrule
\end{tabular}
\end{table}
In particular, only the selected pair shift is very small, while every unselected middle shift exceeds $1.679$. The maximum selected shift is $y_{\max}=0.000025$. For the rational inputs in Section~\ref{sec:example}, the exact computation obtains
\begin{equation}\label{eq:rationalb}
 b_1=\frac{901459825519546636822583}{64000158000124000030000000},\qquad
 b_2=\frac{3156432020673205307112316398419}{1424917254419236908455473260000000}.
\end{equation}
The complete fractions for $R_*$ and the margin are in the accompanying machine-readable result. They yield the inequalities in \eqref{eq:exactnumbers} without floating-point diagonalization. The output estimate $p(e)>e/32$ uses only the positive one-quantum term of \eqref{eq:poisson}, $\exp(-1)>1/3$, and $\sqrt{1-e^2/16}>1/2$ on the stated ranges. Consequently
\begin{equation}\label{eq:rationalrate}
 c_8(\B)>6|\B|\left(\prod_i\frac{e_{i,\min}}{32}\right)\frac{81}{100}
 =\frac{7284619251}{8388608000000000000000000000000000000000}
 >8\times10^{-31}.
\end{equation}
This fraction proves a conditional inequality for the given premises, not the precision of a physical measurement or of a numerical eigenvector. The other output occupations are not approximated away: their nonnegative contributions make the one-quantum estimate a lower bound. The vacuum atoms are outside this strictly positive box and are not needed to prove its contribution.

For completeness, the output law has an explicit harmonic realization. On bosonic Fock space let $H_o=\mathrm d\Gamma(\omega)$ and use the unitary Weyl convention $Y=W(f)=\exp[a^\dagger(f)-a(f)]$, with $|f(\omega)|^2\dd\omega=\nu(\omega)\dd\omega$ and $\norm{f}^2=1$. The coherent vector $W(f)|0\rangle$ has $n$-particle sector weight $e^{-1}/n!$; conditional on that sector, its total-energy law is $\nu^{*n}$. Summing sectors gives \eqref{eq:poisson}, including the vacuum atom. This is the usual independent-emission structure of a harmonic $P(E)$ law~\cite{ingold1992}, applied separately to each output.

A supplied small-release control gives a signed amplitude margin about $-0.6231$ with the same bound method. The certified floor is therefore zero there. This means that the test is inconclusive, not that the actual channel is dark; the near-threshold example is not a uniform estimate over the parameter family.

\section{The full six-spin marker and exact resource bounds}\label{app:marker}
Use cells $C_0=\{0,1,2\}$ and $C_1=\{3,4,5\}$, with $r_j=|1\rangle_j\langle0|$, $n_j=r_jr_j^\dagger$, $N_l=\sum_{j\in C_l}n_j$, and $N=N_0+N_1$. In units $U=1$ the raw marker Hamiltonian is
\begin{equation}\label{eq:marker}
\begin{split}
 H_{\mathrm{raw}}(\phi)={}&6\sum_{j=0}^{5}n_j
 +0.9\sum_{l=0}^{1}\sum_{\substack{i<j\\i,j\in C_l}}n_in_j
 +0.36\sum_{l=0}^{1}\sum_{\substack{i<j\\i,j\in C_l}}(r_ir_j^\dagger+\mathrm{h.c.})\\
 &-0.45\sum_{i=0}^{2}(e^{if}r_{i+3}r_i^\dagger+\mathrm{h.c.})
 +0.24N_0N_1
 -0.75\sum_{l=0}^{1}\left(e^{i\phi}\prod_{j\in C_l}r_j+\mathrm{h.c.}\right),\qquad f=0.41.
\end{split}
\end{equation}
Subtract its lowest eigenvalue $E_0$ to define $H=H_{\mathrm{raw}}-E_0$. The four probes $X_a,X_b,X_c,X_d$ act as Pauli $X$ on marker sites $(2,0,1,3)$ respectively. The displayed witness uses $\phi=\pi/2$; $\phi=0$ is the matched phase control. The marker scale and output strength are fixed as written; no small-release approximation is used.

\subsection{A gap certificate without an eigenvalue error claim}
The Hamiltonian preserves $N$ modulo three. In a computational basis state with cell occupancies $n_0,n_1$, the diagonal entry is
\begin{equation}
 6(n_0+n_1)+0.9\left[{n_0\choose2}+{n_1\choose2}\right]+0.24n_0n_1.
\end{equation}
The absolute row sum of off-diagonal entries is $0.36$ times the number of allowed intracell hops, plus $0.45$ times the number of allowed intercell hops, plus $0.75$ per allowed triple move retained in the relevant block. These moves have distinct targets. Excluding the vacuum from the charge-zero principal minor, exact enumeration of the 63 other rows gives lower eigenvalue bounds
\begin{equation}\label{eq:gersh}
 16.59\quad(q=0,\text{ vacuum removed}),\qquad
 4.08\quad(q=1),\qquad 9.90\quad(q=2).
\end{equation}
The vacuum trial state has energy zero. Interlacing bounds the second eigenvalue in the charge-zero block from below by $16.59$; the other two blocks are bounded below as in \eqref{eq:gersh}. Thus the global ground is unique, lies in charge zero, and has $E_0\le0$. After subtraction, its gap is at least $4.08$. The conservative $g=4$ premise follows. Since each Pauli $X$ changes charge by $\pm1$, it is centered in the ground state, and its norm is exactly one. These conclusions do not depend on the numerical values of the eigenvectors.

The numerical values $E_0\simeq-0.05435658571$ and $g_{\mathrm{num}}\simeq5.21863670827$ are corroborating output only. The spectral-tail and band-reading margins use numerical eigenvectors and remain unverified by interval bounds. The full 64-state computation diagonalizes exact charge blocks and recombines them; it does not discard any charged intermediate state.

\subsection{Exactly matched probes and their limits}
Let $\mathcal U_\phi=e^{i\phi N/3}$. Then $H_{\mathrm{raw}}(\phi)=\mathcal U_\phi H_{\mathrm{raw}}(0)\mathcal U_\phi^\dagger$. In the isolated finite marker's invariant Gibbs state, a word of charged elementary operators can have nonzero expectation only if its total charge is a multiple of three. Two operators chosen from $r_i,r_i^\dagger,n_i$ have total charge in $\{-2,-1,0,1,2\}$, so only total charge zero survives. The conjugation phases then cancel for every pair of times and every inverse temperature. Linear combinations give the same conclusion for the specified elementary $X$ probes. The physical probe axes are held fixed across phases.

Resolvents commute with charge modulo three. Four $X$ insertions have total charge in $\{-4,-2,0,2,4\}$, so their ground-return amplitude is also phase independent. Three insertions admit total charge $\pm3$ and thus permit phase-sensitive amplitudes. A stronger cubic node in a real reference requires its separate reversal hypotheses; it is not inferred for the complex-hopping Hamiltonian \eqref{eq:marker}. Equal isolated-bath data do not imply identical states or spectra after coupling the bath to matter.

\section{Uniform threshold limit and its coefficient}\label{app:threshold}
On the scaled box in \eqref{eq:scaledbox}, one has
\begin{equation}\label{eq:thresholdshifts}
 s_a=U+\delta u,\quad s_b=U+\delta v,\quad
 s_{abc}=G-d,\quad s_{abd}=U-2W+d+\delta(1+u+v).
\end{equation}
At $\delta=0$ the unselected pair shifts tend to $3U+G-d$ for $ac,bc$, $2U-W+d$ for $ad,bd$, and $5U-W+G$ for $cd$. The other triple shifts tend to $4U-2W+G$. Singles are also uniformly positive. With $U/3<W<U/2$ and $d\in[d_-,d_+]\subset(0,G)$, these have positive lower bounds. The selected excited middle denominator is at least $g$. Thus the finite sum in \eqref{eq:Rstar} is uniformly bounded as $\delta\downarrow0$. The resolvent identity gives $B_1=B_1^0+O(\delta)$ and $B_2=B_2^0+O(\delta)$ uniformly, proving \eqref{eq:scaledamp}.

Under the density assumptions of Section~\ref{sec:threshold}, dominated convergence on the fixed compact scaled box gives
\begin{equation}\label{eq:asymconstant}
 C=2\pi\kappa_a\kappa_b
 \int_1^2\!\dd u\int_1^2\!\dd v\int_{d_-}^{d_+}\!\dd d\,
 \frac{u^{\alpha_a}v^{\alpha_b}\,p_c(3U+G-d)p_d(d)
        |B_1^0B_2^0(d)|^2}{(1+u+v)^2}.
\end{equation}
It is finite and nonnegative, and positive if the two-point product is nonzero on a set of positive measure. If that product vanishes, the formula still gives the scaled limit but does not imply a positive leading term. For \eqref{eq:poisson}, $\kappa_a=\kappa_b=\exp(-1)3/16$ and $\alpha_a=\alpha_b=1$. The smooth expansion supplies the $O(\delta)$ remainder in \eqref{eq:delta2}.

\begin{table}[htb]
\centering
\caption{Numerical check of the selected threshold coefficient, using the full microscopic amplitude. The final column is the partial coefficient divided by $\delta^2$; it approaches $C\simeq4.9469197874\times10^{-18}$. The convergence is not an interval quadrature proof.}\label{tab:scaling}
\begin{tabular}{@{}lll@{}}\toprule
$\delta$ & $c_8(\B_\delta)$ & $c_8(\B_\delta)/\delta^2$\\\midrule
$2\times10^{-5}$ & $1.9761671346\times10^{-27}$ & $4.9404178366\times10^{-18}$\\
$1\times10^{-5}$ & $4.9436682504\times10^{-28}$ & $4.9436682504\times10^{-18}$\\
$5\times10^{-6}$ & $1.2363234699\times10^{-28}$ & $4.9452938795\times10^{-18}$\\
$2.5\times10^{-6}$ & $3.0913167499\times10^{-29}$ & $4.9461067999\times10^{-18}$\\\bottomrule
\end{tabular}
\end{table}

The source calculation at $\delta=5\times10^{-6}$ gives $1.23632559098\times10^{-28}$, $1.23632346987\times10^{-28}$, and $1.23632346981\times10^{-28}$ with $3^3$, $5^3$, and $7^3$ Gaussian nodes respectively. Sampled remainders are about $2.58\times10^{-4}$, much below the rigorous budget $0.3216161$. Sampled extrema cannot replace that budget. The table and figures document the coefficient limit after the weak-contact limit, not its interchange with a fixed-$\lambda$ calculation.

\section{The isolated cut and the analytic noncancellation argument}\label{app:cut}
We give the details underlying Proposition~\ref{prop:qualitative}. They also identify the role of each energy assumption. With the coordinates in \eqref{eq:xyz}, the continued point $y=0$ has
\begin{equation}\label{eq:cutenergies}
 e_a=x-U,\quad e_b=\epsilon/3-x,\quad
 e_c=z+U+2\epsilon/3,\quad e_d=G-z.
\end{equation}
Their sum is the physical release $E$, but the individual energies need not be physical. For $0<x<\beta$ and $0<z<W$, direct substitution in \eqref{eq:cost} gives Table~\ref{tab:cut}. Every proper shift other than $s_{ab}$ is positive. A pole at the isolated marker ground state therefore occurs only when the first two flips are $a,b$ in either order. There are four such orders after including the two orders of $c,d$. Inserting $P$ at that middle denominator proves \eqref{eq:residue}. The excited spectrum may be continuous; the isolated ground projection and gap are sufficient.

\begin{table}[htb]
\centering
\caption{All proper-subset shifts on the continued cut. Here $\beta=U+\epsilon/3$, $0<x<\beta$, and $0<z<W$. This table is algebraic; negative individual energies in \eqref{eq:cutenergies} are not physical emissions.}\label{tab:cut}
\begin{tabular}{@{}ll@{}}\toprule
Subset & Shift $s_S$ at $y=0$\\\midrule
$a,b,c,d$ & $x,\ \beta-x,\ 2\beta+z,\ 3W-z$\\
$ab$ & $0$\\
$ac,bc$ & $\beta+x+z,\ 2\beta+z-x$\\
$ad,bd$ & $2W+x-z,\ \beta+2W-x-z$\\
$cd$ & $2(\beta+W)$\\
$abc,abd$ & $z,\ W-z$\\
$acd,bcd$ & $\beta+W+x,\ 2\beta+W-x$\\\bottomrule
\end{tabular}
\end{table}

\begin{lemma}[Reflected resolvent rigidity]\label{lem:glue}
Let $F$ and $K$ be matrix elements of resolvents of nonnegative self-adjoint operators between finite-norm vectors. If $F(x)+K(b-x)=0$ on an interval inside $(0,b)$, $b>0$, then both functions vanish on the right half-plane.
\end{lemma}
\begin{proof}
The identity theorem extends the equality to $0<\operatorname{Re}z<b$. Glue $F(z)$ on $\operatorname{Re}z>0$ to $-K(b-z)$ on $\operatorname{Re}z<b$. The result is entire. On $\operatorname{Re}z\ge b/2$ the resolvent bound is at most $2/b$ times the relevant vector-norm product; on the other half-plane the corresponding bound follows from $K$. The entire function is bounded and hence constant. A positive-real resolvent matrix element tends to zero as its argument tends to $+\infty$, so the constant is zero. Uniqueness of the Stieltjes transform then identifies a zero cross measure.
\end{proof}

Applying the lemma to each bracket of \eqref{eq:residue} shows that the residue is not identically zero if both specified cross measures are nonzero. To connect this to the physical integral, first note that \eqref{eq:qualreg} leaves only the $abc$ matter subset downhill. Its ground contribution vanishes in the ground-return amplitude by centering, while its excited denominators are at least $g-\epsilon>0$. All remaining physical proper-subset denominators have a strictly positive lower bound. Thus the amplitude has a real-analytic germ on the physical simplex.

The continuation can be made explicit. In the complex affine hyperplane $\sum_i e_i=E$, let
\begin{equation}\label{eq:analyticdomain}
\mathcal D=\left\{e:\ \operatorname{Re}s_S>-g\ \text{if }|S|=1,3;
\quad \operatorname{Re}s_S>0\ \text{if }|S|=2\right\}.
\end{equation}
This open convex domain contains the physical positive-energy simplex under \eqref{eq:qualreg}. The reduced outer resolvents in \eqref{eq:reduced} and the full middle resolvent are holomorphic there. Every point of the continued cut in Table~\ref{tab:cut} can be approached within $\mathcal D$: the straight segment from a physical point to that cut point satisfies all strict inequalities until its endpoint. Only $s_{ab}$ tends to zero.

If the integral vanished on a real open output region with positive density, positivity would give $\A=0$ almost everywhere there. Real analyticity makes it zero on the region; its local holomorphic Taylor series then vanishes. The identity theorem on connected $\mathcal D$ gives $\A=0$ throughout $\mathcal D$. Near a cut point, $y\A$ extends holomorphically to $y=0$, because the isolated ground eigenvalue is the only singular part of the selected middle resolvent. Its boundary value is \eqref{eq:residue}. That residue would therefore vanish identically, contradicting Lemma~\ref{lem:glue} and the two nonzero cross measures. This proves Proposition~\ref{prop:qualitative}. The explicit conditions \eqref{eq:qualreg} are sufficient, not asserted necessary.

\section{An ordered matching criterion for even clusters}\label{app:matching}
The isolated-cut geometry also gives an even-cluster extension. Let $2r$ distinguishable flips have attractive matter costs
\begin{equation}\label{eq:generalcost}
 c(S)=\sum_{i\in S}U_i-\sum_{\{i,j\}\subset S}J_{ij},\qquad J_{ij}\ge0.
\end{equation}
Assume the full endpoint is downhill and independent positive output densities support a physical open energy region. Require the amplitude there to have a holomorphic germ defined by actual resolvents, with any projected ground poles explicitly removed; mere finite boundary values on an excited-spectrum cut are not this regularity assumption. Choose an ordered perfect matching $(a_l,b_l)$, $1\le l\le r$, with $\beta_l=J_{a_lb_l}>0$. Require a positive matter link between each consecutive pair of blocks. The marker has a unique normalized ground state, a positive excitation gap, and bounded centered Hermitian probes as in \eqref{eq:resources}--\eqref{eq:probes}.

Let $S_l$ be the prefix of $l$ complete pair blocks. Set $y_l=c(S_l)+e_{S_l}=0$ for $l<r$, and choose independent $0<x_l<\beta_l$. The continued energy assignment
\begin{equation}\label{eq:matchenergy}
 e_{a_l}=-U_{a_l}+\sum_{j\text{ in earlier blocks}}J_{ja_l}+x_l,
 \qquad
 e_{b_l}=-U_{b_l}+\sum_{j\text{ in earlier blocks}}J_{jb_l}+\beta_l-x_l
\end{equation}
satisfies total energy conservation. For every subset $T$ one obtains
\begin{equation}\label{eq:cone}
 c(T)+e_T=
 \sum_{\substack{l:\text{only }a_l\in T}}x_l+
 \sum_{\substack{l:\text{only }b_l\in T}}(\beta_l-x_l)
 +\sum_{\substack{i\in T,\ j\notin T\\j\text{ in an earlier block than }i}}J_{ij}.
\end{equation}
Every term is nonnegative. A partial pair makes the expression strictly positive. If $T$ is a collection of complete blocks but is not a prefix, a positive consecutive-block link crosses from an omitted earlier block to an included later one. Hence only the full prefixes have zero shift.

At these $r-1$ cuts, the surviving chronological orders are exactly the two internal orders of each successive pair. The multi-residue of the full amplitude, with $\lambda^{2r}$ and the output matrix elements removed, is
\begin{equation}\label{eq:multires}
 (-1)^{2r-1}\prod_{l=1}^{r}
 \left[F_{b_la_l}(x_l)+F_{a_lb_l}(\beta_l-x_l)\right].
\end{equation}
Lemma~\ref{lem:glue} and independent $x_l$ variables make this nonzero as an analytic function when every paired cross measure is nonzero. A generic imaginary displacement of the energies, with total zero and every proper subset sum nonzero, connects the physical resolvent germ to a neighborhood of the cut without intersecting a real spectral singularity. The positive unselected shifts in \eqref{eq:cone} allow approach to the multi-cut. The same identity-theorem argument then gives a positive complete leading coefficient at order $\lambda^{4r}$ under the stated physical regularity and output-support assumptions. This criterion uses measured cross-spectral measures together with an ordered attractive matter geometry; microscopic connectivity alone is insufficient.

A numerical example outside the matching hypothesis is the separate four-marker model
\begin{equation}\label{eq:nomatch}
 H_{\mathrm{raw}}=2\sum_{j=1}^4 n_j-0.2\bigl(|1111\rangle\langle0000|+\mathrm{h.c.}\bigr),
 \qquad X_j=\sigma_j^x,
\end{equation}
with zero distinct-site elementary cross measures and a numerically nonzero four-flip amplitude. Its lowest eigenvalue $E_0<0$ is subtracted to obtain the ground-normalized marker Hamiltonian $H=H_{\mathrm{raw}}-E_0$. With $U_i=1$ and $J_{ij}=0.7$, the one-, two-, and three-flip costs are positive and the full release is $0.2$. The zero cross measures follow from the disjoint supports of different $X_i\Om$ in the one- and three-excitation sectors. The unchanged source archive supplies the full-order numerical nonzero check. This explicit four-body source illustrates the limits of a necessary interpretation of the matching criterion; it is not the main three-body marker architecture.

\section{Charged cuts and conditional growth}\label{app:charged}
This supporting result concerns the distinct regime in which an excited marker record is energetically allowed. Let $abc$ be the only downhill proper subset of the target flips, let its release be $\epsilon>0$, and let the marker gap exceed $\epsilon$. A final marker eigenstate $|f\rangle$ has energy $\omega<G$, with total output energy $\epsilon+G-\omega$. In \eqref{eq:amplitude}, replace the final ground bra by $\langle f|$ and restore the adjacent full resolvent $(H+s_{S_3})^{-1}$; the initial-side reduced resolvent remains valid. The final-side ground projection can no longer be removed. At $y_s=e_a+e_b+e_c-\epsilon=0$, only the marker-ground part of the $abc$ intermediate is singular. Exactly the six orders with $d$ last contribute. Their residue is \eqref{eq:charged}, where $\mathcal S_{abc}$ is the complete third-order seed coefficient, with $\lambda^3$ and its output matrix elements removed, evaluated on its own shell.

For a final eigenspace $\Pi_\omega$, summing the squared residue over that eigenspace gives
\begin{equation}\label{eq:chargednorm}
 |\mathcal S_{abc}|^2\langle\Om|X_d\Pi_\omega X_d|\Om\rangle.
\end{equation}
The same expression is a positive spectral measure for a continuous final spectrum. A nonzero seed and positive accessible growth measure give a nonzero residue. The analytic function $y_s\A_f$ then excludes an identically vanishing amplitude on connected regular output windows away from the pole. No integral through the pole is taken. This is a noncancellation statement for resolved records; a total kinetic generator must treat the real sequential process consistently~\cite{koller2010,timm2011}.

With a degenerate ground space, the appropriate condition is conditional, not the product of two separately averaged rates. Let $P_0$ be its projection, $\rho$ the prepared ground density matrix, $S_T$ the seed map within it, and $E_d(J)=P_0X_d\one_J(H)X_dP_0$ the growth effect. The squared inclusive residue is
\begin{equation}\label{eq:conditional}
 \Tr\!\left[E_d(J)S_T\rho S_T^\dagger\right].
\end{equation}
For $\rho=I/2$, $S_T=\operatorname{diag}(1,0)$ and $E_d=\operatorname{diag}(0,1)$, the separate seed and growth averages are positive but \eqref{eq:conditional} is zero. This elementary example is a boundary to scalar factorization, not an asserted non-Abelian microscopic realization. Ground-multiplet scattering has its own ordering structure in the primary literature~\cite{xu2017}.

\end{document}